\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{tikz}
\definecolor{gridteal}{HTML}{006D66}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[colorlinks=true,hypertexnames=false,linkcolor=gridteal,citecolor=gridteal,urlcolor=gridteal]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}

\newcommand{\dist}{\operatorname{dist}}
\hypersetup{pdftitle={Local rules on grids for tasks with finitely many solutions},pdfauthor={Sebastian Ben Daniel}}
\title{Local rules on grids for tasks with finitely many solutions}
\author{Sebastian Ben Daniel\\ \small Ben-Gurion University of the Negev\\ \small \texttt{sebastia@post.bgu.ac.il}}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
A local problem on $\Z^d$ asks for a label at every site such that a fixed constraint, which may read a random input, holds in every small neighborhood. We ask how small the error of a rule with a bounded view can be if no measurable, translation-equivariant rule solves the problem exactly. We study problems for which almost every input has the same finite number of solutions, and these differ in every window of a fixed size. Let the input be independent and $d\ge2$, and suppose that the solutions can be read off within a random distance of finite mean. We show that either there is an exact solution that is a function of the input alone, or the least error of a rule of radius $r$ is exactly of order $1/r$.

The proof transports the solutions of one input to those of another independent input. This shows that the solutions are organized by a finite rotation. A planar path argument then gives the sharp bound. We also determine the error for several explicit problems. Among them are one with error of order $r^{-d}$, one with independent input and error of order $r^{-3/2}$, and one with a mixing input, two solutions and error close to $e^{-r^d}$. The last one shows that independence of the input cannot be replaced by mixing.
\end{abstract}

\section{Introduction}
Let $X=(X_v)_{v\in\Z^d}$ be a stationary random input with values in a finite set. A \emph{task}, or local problem, asks for labels $Y_v$ in a finite set such that a fixed constraint holds at every $v$. The constraint at $v$ reads $X$ and $Y$ within sup-distance $w$ of $v$, for a fixed $w$. Sites also carry independent uniform marks $U_v\in[0,1]$, independent of $X$. Write $\Lambda_r(v)$ for the cube of sup-norm radius $r$ about $v$, and $\Lambda_r=\Lambda_r(0)$. A \emph{radius-$r$ rule} $f$ computes $Y_v$ from the inputs and marks in $\Lambda_r(v)$, in the same measurable way at every $v$. Let
\[
 D_r=\inf_f \PP\{\text{the constraint at }0\text{ is violated}\}
\]
be the least error of a radius-$r$ rule. An \emph{exact solution} is a translation-equivariant measurable function of $(X,U)$ that satisfies every constraint almost surely. It may look at the whole input. Statements about rates in $r$ refer to $r\ge1$.

If almost every input has a valid labeling, then $D_r=O(1/r)$, by Proposition~\ref{prop:upper} below. Suppose that there is no exact solution. How small can $D_r$ be? For general tasks with independent input, $D_r$ is at least $e^{-Cr^d}$, and for $d\ge2$ it can be as small as $e^{-cr^d}$ \cite{gap}. In this paper we show that the answer is completely different for tasks that are rigid.

\subsection{The main result}
Let $\Omega_x$ be the set of valid labelings of the input $x$. Suppose that almost every $\Omega_x$ has the same finite size and that distinct elements of it differ in every window of a fixed size. The \emph{reading radius} $\rho_0$ is the distance one must look around the origin before every locally valid labeling agrees there with a true one. The precise definitions are in Section~\ref{sec:F}.

\begin{theorem}[Finitely many solutions]\label{thm:finiteintro}
Let $d\ge2$ and let the input be independent and identically distributed. Under the above hypotheses, if $\E\rho_0<\infty$, then either there is an exact solution that is a function of the input alone, or there is no exact solution and $D_r\asymp1/r$.
\end{theorem}
So for these tasks the error without an exact solution is as large as Proposition~\ref{prop:upper} allows. In particular error $o(1/r)$ forces an exact solution.

The idea of the proof is to compare the solutions of two independent inputs. Replacing one input by the other in larger and larger boxes carries the solutions of the first to solutions of the second. The moment condition makes this map converge. Its existence forces the solutions to be organized by a finite rotation, and a rotation cannot be followed by a local rule without errors. To see that the errors have density $1/r$, we look for a path between two far points along which the output is a true solution. In two dimensions a path can go around the places where solutions are hard to read, and only the errors of the rule can block it.

\subsection{Explicit tasks}
Table~\ref{tab:scope} collects what is known about $D_r$. The hypotheses of Theorem~\ref{thm:finiteintro} are needed. In the walk task of Theorem~\ref{thm:walks} the input is independent and there are exactly two solutions, but $\rho_0$ has infinite mean and the error is of order $r^{-3/2}$. In Theorem~\ref{thm:side} the input is a finitary factor of independent variables, so it is mixing, there are exactly two solutions and $\rho_0$ is bounded. But the error is at most $\exp(-r^d/\psi(r))$, with $\psi\to\infty$ as slowly as desired, and there is no exact solution. Theorems~\ref{thm:graph} and~\ref{thm:hilbert} treat relative labels on the edges of a stationary random graph, where the error is at least of order $r^{-d}$ and this order is attained.

\begin{table}[t]
\centering
\begin{tabular}{@{}p{.57\linewidth}p{.37\linewidth}@{}}
\toprule
Case & Error if there is no exact solution\\
\midrule
Path, finite hidden Markov input \cite{path} & of order $1/r$\\
No input \cite{gap} & at least $c\,r^{-d}$\\
Independent input, any task \cite{gap} & at least $e^{-Cr^d}$, attained for $d\ge2$\\
Independent input, finitely many solutions, $\E\rho_0<\infty$, $d\ge2$ & of order $1/r$\\
Uniform group labels on a stationary graph & at least $c\,r^{-d}$, attained for $d\ge2$\\
Independent input, coalescing walks, $d=2$ & of order $r^{-3/2}$\\
Mixing input, two solutions & can be at most $\exp(-r^d/\psi(r))$\\
\bottomrule
\end{tabular}
\caption{Lower and upper bounds on $D_r$ for tasks without an exact solution. The constants depend on the task and the input law, and $r\ge1$. ``Finitely many solutions'' stands for condition \eqref{eq:F}.}
\label{tab:scope}
\end{table}

\subsection{Related work}
Local problems of this kind are the locally checkable labeling problems of distributed computing. Greb\'ik and Rozho\v n \cite{gr} relate their complexity on grids to finitary factors and descriptive combinatorics, and Berlow, Bernshteyn, Lyons and Weilacher \cite{bblw} separate classes of problems on $\Z^d$ according to the kind of exact solution that they admit. These papers concern exact solutions. Here we ask how small the error of an inexact rule can be when there is none. For nearest-neighbor constraints on a path, always solvable and driven by a finite hidden Markov input, this is answered in \cite{path}. Either $D_r$ is of order $1/r$, or an exact solution exists and $D_r$ decays at least exponentially. For general tasks with independent input the threshold is found in \cite{gap}, together with a gap for the radius of local rules on tori.

The structural part of Theorem~\ref{thm:finiteintro} is close to the classification of finite and isometric extensions of multidimensional Bernoulli shifts by Kammeyer \cite{kam2,kam,kam3} and to the cocycle rigidity of Schmidt \cite{sch}. The bounds on the error seem to be new.

\section{A general upper bound}
\begin{proposition}\label{prop:upper}
Let the input be stationary. If almost every input has a valid labeling, then $D_r\le C/r$ for all $r\ge1$, with $C$ depending on $d$ and $w$.
\end{proposition}
\begin{proof}
For each pattern of $X$ on $\Lambda_{2a+w}$ that occurs with positive probability, fix labels on the same cube that satisfy all constraints in $\Lambda_{2a}$. Let $r\ge4\max(w,1)$ and $a=\lfloor r/4\rfloor$. The site $v$ finds the site $c$ of smallest mark in $\Lambda_a(v)$ and takes its own label from the fixed labels for the pattern around $c$. This uses radius $3a+w\le r$.
If all sites of $\Lambda_w$ find the same $c$, then $0\in\Lambda_a(c)$ and the constraint at $0$ holds. The cubes $\Lambda_a(v)$, $v\in\Lambda_w$, contain $\Lambda_{a-w}$ and lie in $\Lambda_{a+w}$. So they have the same minimum unless the smallest mark in $\Lambda_{a+w}$ lies outside $\Lambda_{a-w}$, which has probability at most $4dw/(2a+2w+1)=O(1/r)$.
\end{proof}

\section{Finitely many solutions}
\subsection{Every input}
Let the input be independent and identically distributed with full support on a finite set $A$, and let $d\ge2$. We start with the case where the hypotheses hold for every input, where the bounds are exact and the solution has bounded radius.
For $x\in A^{\Z^d}$ let $\Omega_x$ be its set of solutions. Assume that there is $m\ge1$ such that, after enlarging $w$ if necessary,
\begin{equation}\tag{U}\label{eq:U}
 |\Omega_x|=m\ \text{ for every }x,\quad\text{and distinct elements of }\Omega_x\text{ differ on every cube }\Lambda_w(v).
\end{equation}

\begin{theorem}\label{thm:finite}
Under \eqref{eq:U}, with independent full-support input and $d\ge2$, exactly one of the following holds.
\begin{enumerate}
\item There is an exact solution computed by a deterministic rule of bounded radius.
\item There is no exact solution, and $D_r\asymp1/r$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Solutions are read locally.} If $x_n\to x$, limits of solutions of $x_n$ are solutions of $x$, and $m$ solutions that differ pairwise on every $\Lambda_w(v)$ have $m$ distinct limits. So these limits are all of $\Omega_x$.
Hence the set of restrictions of $\Omega_x$ to $\Lambda_{w+1}(v)$ depends continuously on $x$, and by compactness it is determined by $x$ on $\Lambda_R(v)$ for a fixed $R$.
List the $m$ restrictions to $\Lambda_w(v)$ in lexicographic order. Each solution has an index $i_v\in[m]$ at each $v$.
For neighbors $v,v'$ the map $i_v\mapsto i_{v'}$ is a permutation determined by $x$ on $\Lambda_R(v)$. Applied to the inverse map, this shows that it is also determined by $x$ on $\Lambda_R(v')$. Composing along a path gives $T_x(v\to u)\in S_m$, which does not depend on the path, because it follows actual solutions.

\emph{Straightening.} Let $x^0$ be a constant configuration. There $T(v\to u)=h(u-v)$ for a homomorphism $h:\Z^d\to S_m$.
Let $x$ differ from $x^0$ at finitely many sites, and define $b_v(x)=h(u-v)^{-1}T_x(v\to u)$ for $u$ outside a cube $Q$ that contains $\Lambda_{R+1}(z)$ for each of these sites $z$.
This does not depend on $u$ or on $Q$. The complement of $Q$ is connected since $d\ge2$, and $T_x$ agrees with $h$ there.
Now change $x$ at a site $z$ with $|z-v|_\infty>R$, and take $u$ outside a cube that serves both inputs. The complement of $\Lambda_R(z)$ is connected and contains $v$, so $u$ can be reached by a path that avoids $\Lambda_R(z)$, and $T_x$ along this path does not see the change.
Therefore $b_v(x)$ depends only on $x$ in $\Lambda_R(v)$. This defines $b_v$ for all $x$, and the identity
\[
 T_x(v\to v')=b_{v'}(x)^{-1}\,h(v'-v)\,b_v(x)
\]
extends from finite modifications of $x^0$ to all $x$, since each side reads a finite window.
Put $j_v=b_v(i_v)$. The solutions of $x$ then correspond to the elements $j_0\in[m]$, with $j_v=h(v)j_0$.

\emph{A fixed point.} If $h(v)j^*=j^*$ for all $v$, the solution with $j_v\equiv j^*$ has index $i_v=b_v^{-1}(j^*)$, which is read in $\Lambda_R(v)$. This is case 1.

\emph{No fixed point.} By compactness there is $M$ such that labels satisfying all constraints in $\Lambda_M(v)$ agree on $\Lambda_{w+1}(v)$ with a solution, for every $x$ and $v$.
Given a radius-$r$ rule, let $j_v\in[m]\cup\{*\}$ be computed from its output on $\Lambda_w(v)$, with $*$ if the pattern is not in the list. This uses $\Lambda_{r'}(v)$ with $r'=r+w+R$.
Let $K=2r'+1$ and $u\in\{Ke_i,(K+1)e_i\}$. Then $j_0$ and $j_u$ are independent with a common law $\nu$, and if no constraint fails within distance $M$ of the segment from $0$ to $u$ then $j_u=h(u)j_0\in[m]$.
Suppose this equality had probability above $2/3$ for all these $u$. Then $\sum_{j\in[m]}\nu(j)\nu(h(u)j)>2/3$, so some $j^*$ has $\nu(j^*)>2/3$. If $h(u)j^*=k\ne j^*$, the sum is at most $\nu(k)+(1-\nu(j^*))<2/3$. So $h(u)$ fixes $j^*$ for all these $u$, hence so does $h(e_i)=h((K+1)e_i)h(Ke_i)^{-1}$ for each $i$, which is excluded.
Thus for some $u$ a constraint fails within distance $M$ of the segment with probability at least $1/3$, and $D_r\ge c/r$.
An exact solution would make $j_u=h(u)j_0$ almost surely for every $u$. Approximating it by rules of finite radius and letting $|u|\to\infty$ gives the same contradiction.

The upper bound is Proposition~\ref{prop:upper}.
\end{proof}

The straightening step is the known rigidity of finite-valued cocycles over higher-dimensional Bernoulli shifts, due to Kammeyer \cite{kam2,kam} and Schmidt \cite{sch}. We include the short argument because the bounded radius is what the theorem needs.
Condition \eqref{eq:U} cannot be dropped. The walk task of Theorem~\ref{thm:walks} has exactly two solutions almost surely, since the walks in the plane coalesce into one tree, and its error is $r^{-3/2}$. There the relation between two neighbors is decided only where their walks meet, which can be arbitrarily far away.

\subsection{Almost every input}\label{sec:F}
Condition \eqref{eq:U} makes the solutions readable within a bounded radius. Independence allows much more.
Let the input $x$ be independent and identically distributed on $\Z^d$ with $d\ge2$. Assume that for some $m\ge1$ and $w$, almost surely,
\begin{equation}\tag{F}\label{eq:F}
 |\Omega_x|=m,\quad\text{and distinct elements of }\Omega_x\text{ differ on every cube }\Lambda_w(v).
\end{equation}
We take $w$ at least as large as the range of the constraints.
Let $\rho_v(x)$ be the least $s$ such that every labeling satisfying the constraints at all $u\in\Lambda_s(v)$ agrees on $\Lambda_{w+1}(v)$ with an element of $\Omega_x$. By compactness it is almost surely finite. This is the \emph{reading radius}.

\begin{theorem}\label{thm:moment}
Assume \eqref{eq:F} and $\E\rho_0<\infty$, with independent input and $d\ge2$. Then exactly one of the following holds.
\begin{enumerate}
\item There is an exact solution that is a function of the input alone.
\item There is no exact solution, and $D_r\asymp1/r$.
\end{enumerate}
\end{theorem}

The lower bound uses the following estimate in the plane. A path is a sequence of nearest neighbors in $\Z^2$.

\begin{lemma}\label{lem:path}
There are an absolute constant $K$ and a function $\zeta$ with $\zeta(\delta)\to0$ as $\delta\to0$ such that the following holds. Let random sets of red and of blue sites in $\Z^2$ be given, and let $0\le\delta,b\le1$. Suppose that each site is red with probability at most $\delta$ and blue with probability at most $b$, and that in each of the $49$ residue classes modulo $7$ the sites are red independently. Nothing else is assumed about the joint law. Then for every $n\ge1$, with probability at least $1-\zeta(\delta)-Knb$ there is a path from $(0,0)$ to $(n,0)$ in $[-3n,3n]^2$ that avoids all red and blue sites.
\end{lemma}
\begin{proof}
Call red and blue sites marked. One of the two endpoints is marked with probability at most $2\delta+2b$. Suppose that they are not marked and that there is no such path. Let $A$ be the connected component of $(0,0)$ among the unmarked sites of the square. It is finite and does not contain $(n,0)$. Consider all edges of $\Z^2$ with exactly one end in $A$, and their dual edges. Going around a face of $\Z^2$ one enters and leaves $A$ equally often, so every vertex of the dual lattice is on an even number of these dual edges. Hence they decompose into edge-disjoint simple cycles. The straight segment from $(0,0)$ to $(n,0)$ crosses an odd number of these dual edges. So it crosses one of the cycles an odd number of times, and this cycle separates the two endpoints. Let $k$ be its length.

If $k<n$, keep the whole cycle and put $h=k$. It surrounds one of the endpoints and stays within distance $k$ of it. If $k\ge n$, put $h=n$ and keep $h$ consecutive edges of the cycle, starting with one that crosses the segment. In both cases the kept edges form a walk of length $h$ in the dual lattice that starts within distance $O(h)$ of one of the endpoints, and the primal edges that they cross have both ends in $[-3n,3n]^2$. So the end of such an edge that is not in $A$ is marked. A site is an end of at most four edges. So the walk passes at least $h/4$ different marked sites, and at least $h/8$ of them are red or at least $h/8$ are blue.

\emph{Red.} There are at most $K_1h^24^h$ such walks of length $h$, and at most $4^h$ subsets of the ends of the edges that a walk crosses. A fixed set of at least $h/8$ sites contains at least $h/392$ sites of one residue class, so all its sites are red with probability at most $\delta^{h/392}$. The red case therefore has probability at most $K_1\sum_{h\ge1}h^216^h\delta^{h/392}$, which tends to zero with $\delta$.

\emph{Blue.} Let $a$ be a power of two. If $a\le h<2a$, there are at least $a/8$ blue sites within distance $O(a)$ of the two endpoints. Their expected number is at most $K_2a^2b$, so by Markov's inequality this has probability at most $8K_2ab$. Summing over the powers of two $a\le n$ gives at most $16K_2nb$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:moment}]
Write $G(s)=\PP\{\rho_0+w\ge s\}$ and $g(k)=\sum_{s\ge k}G(s)$. Since $\E\rho_0<\infty$, we have $g(k)\to0$ and $M\,G(M-L)\to0$ as $M\to\infty$ for every fixed $L$.

\emph{Step 1: changing finitely many sites.} Let $y,\tilde y$ be random configurations, each with the law of the input, that agree outside a fixed finite set $S\subset\Lambda_L$. They may depend on each other. Put
\[
 I=I(y,\tilde y)=\{v:\dist_\infty(v,S)\le\max(\rho_v(y),\rho_v(\tilde y))+w\}.
\]
A site $v$ belongs to $I$ with probability at most $2G(\dist_\infty(v,S))$.
If $v\notin I$, the two configurations agree on $\Lambda_{s+w}(v)$ with $s=\max(\rho_v(y),\rho_v(\tilde y))$. So each $\omega\in\Omega_y$ agrees on $\Lambda_{w+1}(v)$ with an element of $\Omega_{\tilde y}$, which is unique by \eqref{eq:F}. This gives a bijection $\theta^v:\Omega_y\to\Omega_{\tilde y}$. If $v,v'\notin I$ are neighbors, then $\theta^v(\omega)$ and $\theta^{v'}(\omega)$ both agree with $\omega$ on $\Lambda_w(v')$, so they are equal. Hence $\theta^v$ is constant along every path that avoids $I$.

The set $I$ may be infinite, but it is sparse enough for what follows.
\begin{itemize}
\item Fix $v_0$ and a signed coordinate direction $e$. The expected number of $t\ge L+|v_0|_\infty$ with $v_0+te\in I$ is at most $2g(0)<\infty$. So almost surely the ray $v_0+te$ avoids $I$ for all large $t$, and $\theta^{v_0+te}$ is eventually constant.
\item For two coordinate axes, the square loop of sup-radius $M$ about $0$ in their plane has $8M$ sites, all at distance at least $M-L$ from $S$. It meets $I$ with probability at most $16M\,G(M-L)\to0$. So almost surely infinitely many of these loops avoid $I$. Each large one joins the four rays from $0$ in that plane, so the limits for all directions $e$ agree when $v_0=0$.
\item A shortest path from $Me_1$ to $v_0+Me_1$ has a fixed length and is at distance at least $M-L-|v_0|_\infty$ from $S$. Almost surely infinitely many of these paths avoid $I$, so the limit does not depend on $v_0$.
\end{itemize}
Call the common limit $\theta(y,\tilde y):\Omega_y\to\Omega_{\tilde y}$. It commutes with translations, since it does not depend on $v_0$. If $y_1,y_2,y_3$ each have the input law and differ only in $\Lambda_L$, then comparing restrictions near $te_1$ for large $t$ gives $\theta(y_2,y_3)\circ\theta(y_1,y_2)=\theta(y_1,y_3)$.

\emph{Step 2: comparing two independent inputs.} Let $x,x'$ be independent copies. For finite $A$ let $y_A$ equal $x$ on $A$ and $x'$ elsewhere. This is where independence is used: $y_A$ has the law of the input. There are countably many finite sets, so almost surely Step 1 applies to all pairs at once. Put $\Theta_A=\theta(x',y_A)$.
If $A\supseteq\Lambda_{\rho_v(x)+w}(v)$, each element of $\Omega_{y_A}$ agrees on $\Lambda_{w+1}(v)$ with a unique element of $\Omega_x$. Both sets have $m$ elements, so this defines a bijection $\eta^v_A:\Omega_{y_A}\to\Omega_x$. Put $\Xi^v_A=\eta^v_A\circ\Theta_A$.

Suppose $A\subset B$, that $\Xi^0_A$ is defined, and that some ray from $0$ avoids $I(y_A,y_B)$. Then $\theta(y_A,y_B)=\theta^0$, so $\eta^0_B\circ\theta(y_A,y_B)=\eta^0_A$ and $\Xi^0_B=\Xi^0_A$.

Choose $k_1<k_2<\cdots$ with $\sum_n g(k_n)<\infty$. Pass from $\Lambda_{k_n}$ to $\Lambda_{k_{n+1}}$ in $2d$ steps, extending the box in the directions $e_1,-e_1,e_2,\dots,-e_d$ in turn. In the step for direction $\pm e_j$ every added site $z$ has $\pm z_j\ge k_n+1$. The opposite ray $\{\mp te_j:t\ge0\}$ has distance at least $k_n+1+t$ from the added set, so it meets $I$ with probability at most $2g(k_n)$. This bound does not depend on the number of sites added.
Therefore the event that $\Xi^0_{\Lambda_{k_n}}$ and $\Xi^0_{\Lambda_{k_{n+1}}}$ are both defined and differ has probability at most $4d\,g(k_n)$. Both are defined once $k_n\ge\rho_0(x)+w$. By Borel--Cantelli, $\Xi^0_{\Lambda_{k_n}}$ is eventually constant. Call the limit $\Xi=\Xi(x',x):\Omega_{x'}\to\Omega_x$.

It commutes with translations. Fix $i$ and let $E_n=\Lambda_{k_n}\cup\Lambda_{k_n}(e_i)$. The sites of $E_n\setminus\Lambda_{k_n}$ have $z_i=k_n+1$ and those of $E_n\setminus\Lambda_{k_n}(e_i)$ have $z_i=-k_n$. Using the rays from $0$ in directions $-e_i$ and $e_i$, the maps $\Xi^0$ for the three sets $\Lambda_{k_n}$, $E_n$, $\Lambda_{k_n}(e_i)$ are all defined once $k_n-1\ge\rho_0(x)+w$, and the event that they are defined and not all equal has probability at most $4g(k_n)$. This is summable, so they agree for all large $n$. For large $n$ also $\Xi^0_{\Lambda_{k_n}(e_i)}=\Xi^{e_i}_{\Lambda_{k_n}(e_i)}$, because the two restrictions overlap on $\Lambda_w(e_i)$. The last map is the translate by $e_i$ of $\Xi^0_{\Lambda_{k_n}}$ for the translated inputs. Let $n\to\infty$.

\emph{Step 3: the structure of the solutions.} Let $\mathcal E=\{(x,\omega):\omega\in\Omega_x\}$ with the uniform measure on fibers. Everything here is measurable. Indeed the $m$ elements of $\Omega_x$ are ordered by their restrictions to $\Lambda_w$, and the inputs $x$ for which a given finite pattern extends to an element of $\Omega_x$ form a compact set. The number of points of an invariant subset of $\mathcal E$ over $x$ is invariant, so it is almost surely constant. Hence $\mathcal E$ has at most $m$ ergodic components, and each component $C$ has a constant number $k_C$ of points over almost every $x$, with the uniform measure on them. Let $\mathcal E'$ be the copy of $\mathcal E$ over $x'$.
The function $F=\one\{\Xi(x',x)\omega'=\omega\}$ on $\mathcal E'\times\mathcal E$ is invariant under the diagonal action.
An invariant function on a product of two ergodic systems is measurable with respect to the product of their Kronecker factors. Indeed such a function is the kernel of a Hilbert--Schmidt operator that commutes with the two actions. Its singular spaces are finite dimensional and invariant, and a finite dimensional space that is invariant under commuting unitary operators is spanned by common eigenfunctions. Apply this to $C'\times C$ for each ergodic component $C'$ of $\mathcal E'$. By Fubini's theorem we can fix $x'$ such that for each of the $m$ points $\omega'\in\Omega_{x'}$ the function $F(x',\omega',\cdot)$ on $C$ is measurable with respect to the Kronecker factor $K_C$ of $C$.
Since $\Xi(x',x)$ is a bijection, these $m$ functions separate the points of $C$ over almost every $x$. Therefore $C$ is generated by $x$ and $K_C$.

The input is mixing, so it has no nonconstant eigenfunctions. If $\varphi$ is a unimodular eigenfunction of $C$ with eigenvalue $\chi$, its product over the fiber is an eigenfunction of the input with eigenvalue $\chi^{k_C}$, so $\chi^{k_C}=1$. Then $\varphi^{k_C}$ is invariant, hence constant, and $\varphi$ takes finitely many values.
For two different eigenvalues, the conditional expectation of $\varphi\overline{\varphi'}$ given $x$ is an eigenfunction of the input with a nontrivial eigenvalue, so it is zero. So the eigenfunctions are orthogonal conditionally on $x$, and there are at most $k_C$ eigenvalues. Each is simple, because $C$ is ergodic. Thus $K_C$ is a finite abelian group with $\Z^d$ acting through a homomorphism $a_C:\Z^d\to K_C$ that is onto.
It is independent of $x$, because the conditional expectation of each nontrivial eigenfunction given $x$ is zero, and together with $x$ it generates $C$, so $|K_C|=k_C$.
Each solution $\omega$ in $C$ has a label $\kappa_v(\omega)\in K_C$ at every $v$, with $\kappa_{v}(\omega)=\kappa_0(\omega)+a_C(v)$.

If $k_C=1$ for some component, that component gives a solution as an equivariant function of $x$. This is case 1.

\emph{Step 4: the lower bound when $k_C\ge2$ for every component.} First, there is no exact solution. Suppose $Y$ were one. The fibers are finite, so the law of $(X,Y)$ is absolutely continuous with respect to the measure on $\mathcal E$, and the component $C$ and the label $\kappa_0(Y)\in K_C$ are defined almost surely. The component would be translation invariant, hence almost surely constant. Let $\chi$ be a nontrivial character of $K_C$. Then $\chi(\kappa_0(Y))$ would be an eigenfunction, with nontrivial eigenvalue, of the independent field $(X,U)$, which is mixing.

Let $J_v(\omega)=(C,\kappa_v(\omega))$ record the component of $\omega$ and its label at $v$, and let $T_u(C,\kappa)=(C,\kappa+a_C(u))$, so that $J_u=T_uJ_0$. Choose a fixed $R\ge1$ and functions $\psi_v$, translates of each other, that assign a pair $(C,\kappa)$ with $\kappa\in K_C$ to every pattern of input and labels on $\Lambda_R(v)$, valid or not, and that equal $J_v(\omega)$ with probability at least $1-1/(10m)$ for $\omega$ uniform in $\Omega_x$. Then with probability at least $9/10$ over $x$, $\psi_v$ is correct for every $\omega\in\Omega_x$.

Take a radius-$r$ rule with $r\ge1$, output $Y$ and violation probability $p$. Let $s\ge R+w+2$ be an integer that will be chosen below and depends on neither $r$ nor the rule. Put
\[
 n=\Bigl\lceil\frac{2(r+R)+1}{s}\Bigr\rceil,\qquad L=ns,\qquad u\in\{Le_i,(L+1)e_i:1\le i\le d\}.
\]
The values $\psi_0(X,Y)$ and $\psi_u(X,Y)$ depend on disjoint cubes, so they are independent with a common law $\nu$. Suppose that $\psi_u(X,Y)=T_u\psi_0(X,Y)$ had probability above $2/3$ for all these $u$. As in the proof of Theorem~\ref{thm:finite}, $\nu$ would have an atom $(C,\kappa)$ of mass above $2/3$ fixed by every $T_u$, so $a_C(e_i)=a_C((L+1)e_i)-a_C(Le_i)=0$ for every $i$ and $|K_C|=1$, which is excluded. Hence for some $u$ the equality fails with probability at least $1/3$. Fix this $u$, let $e_i$ be its direction, and let $e_j$ be another coordinate direction.

\emph{Step 5: a path along which $Y$ is a solution.} For $z\in\Z^2$ let $x_z=s(z_1e_i+z_2e_j)$. Let $Q_z$ be the union of the cube $\Lambda_{R+1}(x_z)$ and the four straight segments from $x_z$ to the points $x_{z'}$ with $z'$ a neighbor of $z$, including all sites on them. Call $z$ \emph{red} if $\rho_v(X)>s$ for some $v\in Q_z$, and \emph{blue} if some constraint in $\Lambda_{2s}(x_z)$ fails for $Y$.

Suppose that a path from $(0,0)$ to $(n,0)$ avoids all red and blue sites, and let $Q$ be the union of the sets $Q_z$ along it. It is connected and contains $\Lambda_R$ and $\Lambda_R(u)$, also when $u=(L+1)e_i$. Since $Q_z\subseteq\Lambda_s(x_z)$, every $v\in Q$ satisfies $\rho_v(X)\le s$, and all constraints in $\Lambda_s(v)$ hold for $Y$. So $Y$ agrees on $\Lambda_{w+1}(v)$ with an element of $\Omega_X$. By \eqref{eq:F} neighboring $v$ give the same element, so there is one $\omega\in\Omega_X$ that agrees with $Y$ on $Q$. If $\psi_0$ and $\psi_u$ are correct on all of $\Omega_X$, then $\psi_u(X,Y)=J_u(\omega)=T_uJ_0(\omega)=T_u\psi_0(X,Y)$.

We check the hypotheses of Lemma~\ref{lem:path}. Consider the labelings of $\Lambda_{s+w}(v)$ that satisfy all constraints in $\Lambda_s(v)$, and their restrictions to $\Lambda_{w+1}(v)$. Almost surely these include the $m$ distinct restrictions of the elements of $\Omega_X$, and $\rho_v(X)\le s$ exactly if there are no others. So up to a null set the event $\rho_v(X)\le s$ depends only on the input in $\Lambda_{s+w}(v)$, and whether $z$ is red depends only on the input in $\Lambda_{2s+w}(x_z)$. If $z\ne z'$ are congruent modulo $7$, then $x_z$ and $x_{z'}$ are at distance at least $7s>2(2s+w)$. So red sites in one residue class are independent. A site is red with probability at most
\[
 \delta_s=\bigl((2R+3)^d+4s\bigr)\,\PP\{\rho_0>s\},
\]
which tends to zero as $s\to\infty$, because $s\,\PP\{\rho_0>s\}\le\E[\rho_0\one\{\rho_0>s\}]$. It is blue with probability at most $(4s+1)^dp$. The lemma gives
\[
 \frac13\ \le\ \frac15+\zeta(\delta_s)+Kn(4s+1)^dp .
\]
Now fix $s$ with $\zeta(\delta_s)\le1/15$. Then $Kn(4s+1)^dp\ge1/15$. As $s$ and $R$ are fixed, $n=O(r)$ and $p\ge c/r$ for a constant $c>0$. The upper bound is Proposition~\ref{prop:upper}.
\end{proof}

\begin{remark}[An example with unbounded reading radius]\label{rem:example}
Let the input at $v$ be two independent fair bits $a_v,\beta_v$. Ask for labels $(Y_v,W_v)\in\{0,1\}^2$ such that $Y$ differs at any two neighboring sites and $W_v=a_v\oplus\beta_vW_{v+e_1}$. Almost surely every ray in direction $e_1$ meets a site with $\beta=0$, so $W$ is determined by the input and there are exactly two solutions, which differ at every site. The reading radius is unbounded with an exponential tail, since one has to look as far as the next zero of $\beta$. So \eqref{eq:F} and the moment condition hold and \eqref{eq:U} fails. There is no exact solution, because $Y$ would be a checkerboard. So $D_r\asymp1/r$ by Theorem~\ref{thm:moment}.
\end{remark}

Independence is used in Step 2, where part of the input is replaced without changing its law. Theorem~\ref{thm:side} shows that the conclusion fails for inputs that are merely mixing, even though there the two solutions differ at every vertex and the reading radius is bounded.
The walk task of Theorem~\ref{thm:walks} satisfies \eqref{eq:F} with $m=2$ but not $\E\rho_0<\infty$. Two neighboring vertices can have walks that stay apart for time $r$, with probability of order $r^{-1/2}$, and only their meeting fixes the relation between the two labels.

\section{Errors of some explicit tasks}
\subsection{Uniform labels on a random graph}
Let $G$ be a finite group of order $q\ge2$.
Let $H$ be a random subgraph of the nearest-neighbor graph of $\Z^d$ with stationary law, and let $Z=(Z_v)$ be independent uniform elements of $G$, independent of $H$.
The input at $v$ lists the edges of $H$ at $v$ and the values $X_{uv}=Z_u^{-1}Z_v$ on them.
The task is $Y_u^{-1}Y_v=X_{uv}$ on every edge of $H$. Let $\theta$ be the probability that the component of $0$ in $H$ is infinite.

\begin{theorem}\label{thm:graph}
If $\theta=0$ there is an exact solution. If $\theta>0$ there is none, and
\[
 D_r\ \ge\ \Bigl(1-\frac1q\Bigr)\frac{\theta}{(4r+7)^d}\qquad\text{for every }r\ge0 .
\]
So for these tasks error $o(r^{-d})$ along any sequence of radii forces an exact solution.
\end{theorem}
\begin{proof}
If all components are finite, give the vertex of smallest mark in each component the label $1$ and transport it along edges.

Let $\theta>0$ and fix a radius-$r$ rule. Put $R=2r+3$.
If the component of $0$ is infinite, $H$ contains a path from $0$ inside $\Lambda_R$ to a vertex $y$ with $|y|_\infty=R$. Choose the path and $y$ as a function of $H$.
The output at $v$ depends on $Z$ only through $\Lambda_{r+1}(v)$, and the cubes $\Lambda_{r+1}$ and $\Lambda_{r+1}(y)$ are disjoint.
Condition on $H$ and $U$. Multiplying $Z$ on $\Lambda_{r+1}(y)$ on the left by a uniform $g\in G$ preserves the law of $Z$ and both outputs $Y_0,Y_y$, and it replaces $Z_0^{-1}Z_y$ by $Z_0^{-1}gZ_y$, which is uniform.
Hence $Y_0^{-1}Y_y=Z_0^{-1}Z_y$ with probability $1/q$. When it fails, some edge of the path is violated.
So with probability at least $\theta(1-1/q)$ there is a violated vertex in $\Lambda_R$, and a union bound over $(4r+7)^d$ vertices gives the estimate.

Now suppose $Y$ is an exact solution. Given $\delta>0$ choose $R$ and a radius-$R$ rule with output $\varphi_v$ such that $\PP\{Y_0\ne\varphi_0\}\le\delta$.
Let $C$ be the component of $0$. For $M>R$ let $y$ be uniform on $C\cap\Lambda_M$, chosen with extra randomness. By stationarity,
\[
 \PP\{Y_y\ne\varphi_y\}
 =\E\Bigl[\one\{Y_0\ne\varphi_0\}\sum_{v\in C\cap\Lambda_M}\frac1{|C\cap\Lambda_M(v)|}\Bigr]\le2^d\delta .
\]
For the inequality cover $\Lambda_M$ by the $2^d$ cubes $Q$ with sides $[0,M]$ or $[-M,0]$. If $v\in Q$ then $Q\subseteq\Lambda_M(v)$, so the terms with $v\in C\cap Q$ sum to at most one.
Since $Y$ is exact, $Y_0^{-1}Y_y=Z_0^{-1}Z_y$. On the event $|y|_\infty>2R+2$ the previous argument shows that $\varphi_0^{-1}\varphi_y=Z_0^{-1}Z_y$ has conditional probability $1/q$ given $H$, $U$ and $y$.
On the event that $C$ is infinite, $\PP\{|y|_\infty\le2R+2\mid H\}\to0$ as $M\to\infty$. Letting $M\to\infty$ gives $\theta(1-1/q)\le(1+2^d)\delta$, which is false for small $\delta$.
\end{proof}

\subsection{The exponent \texorpdfstring{$d$}{d} is attained}
\begin{theorem}\label{thm:hilbert}
For every $d\ge2$ there is a stationary ergodic input on $\Z^d$ and a task with no exact solution and $D_r\asymp_d r^{-d}$.
\end{theorem}
\begin{proof}
Use the previous task with $G=\{\pm1\}$ and $H$ a random bi-infinite Hilbert-type path.
In dimension $d$ there are nearest-neighbor Hamiltonian paths of the cubes $[0,2^k)^d$ that visit each dyadic subcube of side $2^j$, $j\le k$, in one interval of $2^{jd}$ consecutive steps. These are the discrete Hilbert curves, see \cite{an} for general $d$.
Place such a path about a uniform random vertex of the cube, together with the partitions into dyadic subcubes, and let $k\to\infty$ along a subsequence for which the joint law converges.
The limit is stationary. Almost surely every vertex has two neighbors in $H$, and for each $j$ the grid is partitioned into cubes of side $2^j$, each traversed in one interval.
Each of these properties is a condition on finite windows for each $j$, up to boundary effects that vanish in the limit. They pass to almost every ergodic component. Fix one. All components of $H$ are infinite, so $\theta=1$.
Independent uniform signs $Z$ keep the joint law ergodic, because an independent field is weakly mixing, and Theorem~\ref{thm:graph} gives the lower bound and the absence of an exact solution.

For the upper bound let $r\ge4$, let $2^j$ be the largest power of two with $2^j\le r/4$, and put $a=2^{jd}$.
The vertices within path-distance $a$ of $v$ lie in the level-$j$ cube of $v$ or in the next or previous cube along the path. These are adjacent cubes, so all of them are within sup-distance $2\cdot2^j<r$ of $v$.
Thus $v$ sees the whole path interval of $2a+1$ vertices about it.
It finds the vertex $c$ of smallest mark there and outputs the product of the signs along the path from $c$ to $v$, which is $Z_cZ_v$.
Consecutive vertices with the same $c$ agree. They choose different $c$ with probability $1/(a+1)$, since the smallest mark in the union of two intervals must be at one of its two ends.
Each vertex has two edges, so $D_r\le2/(a+1)=O_d(r^{-d})$.
\end{proof}

\subsection{Coalescing walks in the plane}
Here is a simple task with independent input whose error lies strictly between $1/r$ and $r^{-2}$.

Let $d=2$. Give each $v\in\Z^2$ independent fair bits, a direction $\xi_v\in\{e_1,e_2\}$ and a sign $s_v\in\{\pm1\}$.
Write $n(v)=v+\xi_v$. The task is
\[
 Y_v=s_v\,Y_{n(v)}\qquad\text{for every }v,\qquad Y_v\in\{\pm1\}.
\]
The arrows form coalescing random walks. With $Z$ independent fair signs and $s_v=Z_vZ_{n(v)}$ the signs $s$ are again independent and fair given $\xi$, because the arrow graph has no cycles. So this is a task of the kind in Theorem~\ref{thm:graph}, with independent input.

\begin{theorem}\label{thm:walks}
This task has no exact solution, and $D_r\asymp r^{-3/2}$.
\end{theorem}
\begin{proof}
Every component is infinite, so Theorem~\ref{thm:graph} excludes an exact solution.

\emph{Lower bound.} Follow the arrows from $0$ for $T=4r+6$ steps, ending at $y$. Then $|y|_\infty\ge T/2=2r+3$.
As in the proof of Theorem~\ref{thm:graph}, conditionally on $\xi$ and $U$ some constraint along this path fails with probability at least $1/2$.
The first coordinate after $t$ steps is a sum of $t$ fair bits. By Kolmogorov's inequality it stays within $\sqrt T$ of $t/2$ for all $t\le T$ with probability at least $3/4$.
This event depends only on $\xi$. So with probability at least $3/8$ there is a failed constraint at one of at most $T(2\sqrt T+1)\le3T^{3/2}$ fixed vertices. Hence $D_r\ge1/(8T^{3/2})$.

\emph{Upper bound.} Fix $a\ge1$. Let $\kappa(v)$ be the vertex of smallest mark in $\Lambda_a(v)$. Put
\begin{align*}
 S&=\{v:\kappa(v)\ne\kappa(n(v))\},\\
 O&=\{v: v=n^a(u)\text{ for some }u\},\qquad S'=S\cap O .
\end{align*}
Let $c(v)$ be the first vertex of $S'$ strictly after $v$ along the arrows, and let $Y_v$ be the product of the signs $s$ from $v$ up to but not including $c(v)$.
If $n(v)\notin S'$ then $c(v)=c(n(v))$ and the constraint at $v$ holds. So a violation at $v$ requires $n(v)\in S'$.

The rule is local. All vertices at least $a$ steps after $v$ are in $O$.
Along $4a+2$ further steps the sup-norm displacement is at least $2a+1$, so $\kappa$ cannot stay constant, and a vertex of $S$ occurs.
Hence $c(v)$ is within $5a+3$ steps. Membership in $S'$ is decided within distance $a+1$ of the vertex in question. Radius $10a$ suffices.

It remains to estimate the density. Each vertex has at most two predecessors, so by stationarity
\[
 \PP\{n(0)\in S'\}\le2\,\PP\{0\in S'\}=2\,\PP\{0\in S\}\,\PP\{0\in O\}.
\]
The last step uses independence. The event $0\in O$ depends on arrows strictly before $0$ and $0\in S$ on $\xi_0$ and the marks.
Comparing the symmetric difference with the union of two neighboring cubes gives $\PP\{0\in S\}=1/(a+1)$.
For the second factor, the vertices on the antidiagonal $t$ steps back whose walk passes through $0$ form an interval. Let $L_t$ be its length. Its two ends move independently, and $L_{t+1}-L_t$ equals $-1,0,1$ with probabilities $\frac14,\frac12,\frac14$ until absorption at $0$.
So $2L_t$ is a simple random walk from $2$ observed at even times, and by reflection
\[
 \PP\{0\in O\}=\PP\{L_a\ge1\}=\PP\{W_{2a}\in\{0,2\}\}\le\frac2{\sqrt{\pi a}},
\]
where $W$ is a simple random walk from $0$. Therefore $D_{10a}\le(4/\sqrt\pi)\,a^{-3/2}$.
\end{proof}

\begin{table}[t]
\centering
\begin{tabular}{rccc}
\toprule
$a$ & violation density & density${}\times a^{3/2}$ & $\PP\{0\in O\}\times\sqrt a$\\
\midrule
4 & $7.13\cdot10^{-2}$ & 0.570 & 0.984\\
8 & $3.04\cdot10^{-2}$ & 0.687 & 1.050\\
16& $1.18\cdot10^{-2}$ & 0.753 & 1.087\\
32& $4.42\cdot10^{-3}$ & 0.800 & 1.105\\
64& $1.59\cdot10^{-3}$ & 0.813 & 1.117\\
\bottomrule
\end{tabular}
\caption{Simulation of the rule in Theorem~\ref{thm:walks} on a $1536\times1536$ torus, three runs per row. The last column should approach $2/\sqrt\pi\approx1.128$.}
\end{table}

\subsection{Inputs with long memory and two solutions}
\begin{theorem}\label{thm:side}
Let $d\ge1$ and let $\psi(r)\to\infty$. There are a stationary input on $\Z^d$ with finite alphabet, which is a finitary factor of independent variables, and a task with exactly two solutions almost surely, such that no exact solution exists and
\[
 D_r\le \exp\bigl(-r^d/\psi(r)\bigr)\qquad\text{for all large }r .
\]
\end{theorem}
\begin{proof}
We may replace $\psi(r)$ by the smaller function $\min\{r^{d/2},\inf_{s\ge r}\psi(s)\}$, which still tends to infinity. So we may assume that $\psi$ is nondecreasing and $2\le\psi(r)\le r^{d/2}$ for large $r$.

\emph{The input.} Take independent fields: fair signs $Z_v$, fair bits $\beta_v\in\{0,1\}$, and for each $j\ge1$ uniform marks $(U^j_v)_v$. All variables at $v$ can be coded into one uniform variable.
The \emph{level} of $v$ is $\ell(v)=1+\min\{i\ge0:\beta_{v+ie_1}=0\}$, so $\PP\{\ell(v)=j\}=2^{-j}$, and whether $\ell(v)=j$ is visible within distance $j$.
Given integers $h_1<h_2<\cdots$, let $\kappa_j(v)$ be the vertex of smallest mark $U^j$ in $\Lambda_{h_j}(v)$.
The input at $v$ consists of $\beta_v$, the products $Z_vZ_{v+e_i}$ for $1\le i\le d$, and one extra bit
\[
 b_v=Z_v\,Z_{\kappa_{\ell(v)}(v)} .
\]
The level is almost surely finite, so this is a finitary factor of independent variables. In particular it is mixing.

\emph{The task.} Labels are signs, with $Y_vY_{v+e_i}=Z_vZ_{v+e_i}$ for all $v$ and $i$. The bits $\beta,b$ are not constrained. The only solutions are $Z$ and $-Z$.

\emph{No exact solution.} Suppose $Y$ is one, a function of the input and of independent marks $U$. Then $Y_vZ_v$ does not depend on $v$. It is a translation-invariant function of independent variables, hence almost surely a constant $c\in\{\pm1\}$.
Replacing $Z$ by $-Z$ preserves the joint law and leaves every input bit unchanged, so it preserves $Y$ and changes $c$ to $-c$. This is a contradiction.

\emph{The rule.} At radius $r$ fix a level $j=j(r)\le r/2$. Let $v$ look for the first vertex $u$ of level $j$ in $\Lambda_{\lfloor r/2\rfloor}(v)$, in a fixed order of displacements, and output
\[
 Y_v=(Z_vZ_u)\,b_u=Z_v\,Z_{\kappa_j(u)} .
\]
The product $Z_vZ_u$ is read along edges in the view. If there is no such $u$, output $1$.

The constraint at $0$ involves $0$ and the vertices $e_i$, whose chosen vertices $u$ lie in $\Lambda_r$ when $r\ge2$. If all of them find some $u$ and $\kappa_j$ is constant on $\Lambda_r$, the constraint holds.
For $h_j>r$ the cubes $\Lambda_{h_j}(u)$, $u\in\Lambda_r$, all contain $\Lambda_{h_j-r}$ and lie in $\Lambda_{h_j+r}$. So $\kappa_j$ is constant on $\Lambda_r$ unless the smallest mark in the larger cube misses the smaller one, which has probability at most $2dr/h_j$.
Since $\Lambda_{\lfloor r/2\rfloor}$ contains at least $c_dr^d/j$ disjoint segments of length $j$ in direction $e_1$, a given vertex finds no $u$ with probability at most $\exp(-c_dr^d/(j2^j))$. Therefore
\[
 D_r\le\frac{2dr}{h_j}+(d+1)\exp\Bigl(-\frac{c_dr^d}{j2^j}\Bigr).
\]
Let $j(r)$ be the largest $j\le r/2$ with $j2^j\le c_d\psi(r)/2$. It is defined for large $r$, is nondecreasing and tends to infinity, so each level is used for only finitely many $r$.
Let $R_j$ be the largest of these, or one for an unused level, and put $h_j\ge R_j\exp(R_j^d)$, increasing in $j$. The choice of $j(r)$ does not involve the $h_j$, so this is consistent.
Then $D_r\le2d\,e^{-r^d}+(d+1)e^{-2r^d/\psi(r)}\le e^{-r^d/\psi(r)}$ for large $r$.
\end{proof}

\begin{remark}\label{rem:side}
The extra bits are what matters. Each says how $Z_v$ compares with a far reference point, so a small view can orient itself consistently with a region exponentially larger than the view. The reference points change with the level and never settle.
Theorem~\ref{thm:graph} is not contradicted, since there the input contains nothing beyond the graph and the relative labels.
For $d=1$ the theorem marks the limit of the path classification. With a finite hidden Markov input, error $o(1/r)$ already forces an exact solution.

The errors in the theorem are only slightly larger than $e^{-Cr^d}$, the threshold for independent inputs in \cite{gap}.
\end{remark}

\begin{table}[t]
\centering
\begin{tabular}{rcc}
\toprule
$h$ & violation density & density${}\times h$\\
\midrule
25 & $4.77\cdot10^{-2}$ & 1.19\\
50 & $2.53\cdot10^{-2}$ & 1.26\\
100& $1.28\cdot10^{-2}$ & 1.28\\
200& $6.65\cdot10^{-3}$ & 1.33\\
400& $4.20\cdot10^{-3}$ & 1.68\\
\bottomrule
\end{tabular}
\caption{The rule of Theorem~\ref{thm:side} in the plane at fixed radius $r=12$ and level $j=3$, on a $2048\times2048$ torus, four runs per row. In these runs the error is governed by $h$, not by $r$, and passes below $r^{-2}=6.9\cdot10^{-3}$. Every vertex found a level-3 vertex. In general some do not, so at fixed $r$ and $j$ the error does not tend to zero as $h\to\infty$.}
\end{table}

\section{Open problems}
\begin{question}
Let the input be independent and $d\ge2$, and assume \eqref{eq:F} but not $\E\rho_0<\infty$. Can $r^dD_r$ tend to zero, even along a sequence, without an exact solution? In the walk task $\rho_0$ has infinite mean and $D_r\asymp r^{-3/2}$. For which tails of $\rho_0$ is $D_r$ still of order $1/r$?
\end{question}
\begin{question}
Which exponents $a$ occur as $D_r\asymp r^{-a}$ for tasks with independent input and finitely many solutions, in the sense of \eqref{eq:F}? The results above give $a=1$ for $d\ge2$ and $a=\frac32$ for $d=2$.
\end{question}

\section*{AI disclosure}
Generative AI tools were used substantially in this work. The results, proofs and simulations were developed with OpenAI Codex and Anthropic's Claude Opus~5.6, working from research questions and directions given by the author. Claude also checked the proofs and wrote much of the text in its present form. The author takes full responsibility for the content. No AI tool is an author.

\end{document}